\documentclass[12pt]{article}
\usepackage{mathrsfs,amsmath,amssymb,amsfonts,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm,enumitem,needspace}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Q}{\mathcal Q}
\newcommand{\HH}{\mathcal H}
\newcommand{\op}{\mathrm{op}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\otmin}{\otimes_{\min}}
\newcommand{\vN}{\mathrm{W}^*}
\newcommand{\ess}{\mathrm{ess}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{DOI: #1}}}
\allowdisplaybreaks[1]
\hypersetup{pdftitle={The random Akemann--Ostrand conjecture for free groups},pdfauthor={Zhenyu Sun}}
\title{The random Akemann--Ostrand conjecture\\for free groups}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We give a proposed proof of the random Akemann--Ostrand conjecture of Hayes, Jekel and Kunnawalkam Elayavalli. The same tuple of $r\ge2$ independent Haar unitaries acts on matrices by left and right multiplication. For each polynomial in these actions, we compute the almost sure limit of its norm on the orthogonal complement of the words of length at most~$\ell$. At fixed~$\ell$ the limit is the corresponding norm on the free group factor. As~$\ell$ tends to infinity, it decreases to the spatial tensor norm. The test matrices need no operator norm bound.

The same limits hold for independent GUE matrices. A two-trace expansion bounds the expected number of squared singular values beyond any fixed threshold above the spatial spectrum. Gaussian rotations and unitary invariance then locate the corresponding right singular vectors near spaces of short words. In both models we obtain Hausdorff convergence of the squared singular spectra and eventual agreement of multiplicities on intervals in spatial gaps whose endpoints avoid the limiting spectrum.

The random embeddings are weakly coarse and their images are algebraically closed in the sense of continuous logic. We characterize existentiality by matching quadratic coefficients of one centered unitary at each matrix level. An explicit subgroup inclusion shows how weak coarseness can coexist with failure of this criterion.
\end{abstract}

\setcounter{tocdepth}{1}
\tableofcontents
\clearpage
\section{Introduction}

Let~$U_1,\ldots,U_r$ be independent Haar unitaries of size~$n$. When the same tuple acts on a matrix from the left and from the right, the identity matrix is a distinguished vector. For example, the averaging operator
\begin{equation}\label{average}
     \mathcal A_n\xi=\frac1{2r}\sum_{j=1}^r
          (U_j\xi U_j^*+U_j^*\xi U_j)
\end{equation}
fixes~$1$. Its spatial counterpart has norm~$\sqrt{2r-1}/r<1$ for~$r\ge2$. Indeed the diagonal free group acts freely on the product of two copies of the group, so this norm is the spectral radius of simple random walk on the $2r$-regular tree~\cite[Theorem~3]{Kes}.

Excluding the identity alone cannot give a norm bound for all left--right polynomials. Conjugating~$\mathcal A_n$ by left multiplication by~$w(U)$ moves the fixed vector to~$w(U)$ without changing the spatial norm. If~$w$ is reduced and longer than~$\ell$, then~$w(U)$ is asymptotically orthogonal to every word of length at most~$\ell$. The random Akemann--Ostrand conjecture of Hayes, Jekel and Kunnawalkam Elayavalli~\cite[Conjecture~1.1]{HJK} asks whether testing against sufficiently many words removes every such obstruction. The following estimate allows every test matrix in the normalized Hilbert--Schmidt unit ball.

\subsection{The norm limit}

Fix~$2\le r<\infty$ and write~$M=L(\F_r)$ with its canonical trace~$\tau$. Use either of the following pairs~$(A^{(n)},a)$, with the product law across sizes.
\begin{itemize}[nosep]
\item $U^{(n)}$ consists of~$r$ independent Haar unitaries, and~$u$ is the tuple of free Haar generators of~$M$.
\item $X^{(n)}$ consists of~$r$ independent GUE matrices with~$\E\tr_n(X_j^2)=1$, and~$s$ is a free standard semicircular family generating~$M$.
\end{itemize}
Here~$\tr_n=n^{-1}\Tr$ and~$\HH_n=L^2(M_n(\C),\tr_n)$. Write~$L_xR_y\xi=x\xi y$ and let~$\|\cdot\|_{\op}$ denote operator norm on~$\HH_n$, to distinguish it from the matrix norm~$\|\xi\|$. For finitely many noncommutative $*$-polynomials put
\begin{equation}\label{models}
\begin{aligned}
    D_n&=\sum_j L_{p_j(A^{(n)})}R_{q_j(A^{(n)})}
                    &&\text{on }\HH_n,\\
    D_M&=\sum_j L_{p_j(a)}R_{q_j(a)}
                    &&\text{on }L^2(M),\\
    d&=\sum_j p_j(a)\otimes q_j(a)^{\op}
                    &&\text{in }M\otmin M^{\op}\,.
\end{aligned}
\end{equation}
The spatial norm~$\|d\|$ uses left multiplication on the first copy of~$L^2(M)$ and right multiplication on the second. Let~$\Pi_{n,\ell}$ and~$\Pi_\ell$ project onto the spans of the words of length at most~$\ell$ in the respective generators and their adjoints. Count each word once, with~$X_j^*=X_j$ for GUE and reduced words for Haar. Include the empty word for~$\ell\ge0$ and set~$\Pi_{n,-1}=\Pi_{-1}=0$.

\begin{theorem}[Random Akemann--Ostrand estimate]\label{main}
In either model, almost surely the following hold simultaneously for all polynomials in~\eqref{models} and all integers~$\ell\ge-1$.
\begin{align}
     \lim_{n\to\infty}\|D_n(1-\Pi_{n,\ell})\|_{\op}
         &=\|D_M(1-\Pi_\ell)\|\,,\label{fixed}\\
     \lim_{\ell\to\infty}\lim_{n\to\infty}
          \|D_n(1-\Pi_{n,\ell})\|_{\op}
         &=\|D_M\|_{\ess}=\|d\|\,.\label{ao}
\end{align}
\end{theorem}

Here~$\|\cdot\|_{\ess}$ denotes the norm modulo compact operators on~$L^2(M)$. The case~$\ell=-1$ gives the full norm limit. Letting~$\ell$ tend to infinity then recovers the spatial norm. In the Haar case the last equality in~\eqref{ao} is the norm identity underlying the classical Akemann--Ostrand theorem~\cite{AO}. The finite-dimensional statement retains the contribution of each fixed word space before passing to this quotient.

\paragraph{Comparison with Conjecture~1.1.}
For~$\alpha=\sum_{v,w}\alpha_{v,w}\,v\otimes w\in\C[\F_r]\odot\C[\F_r]$, let~$w^{\rm rev}$ reverse the order of the letters, keeping their signs. With~$\mathrm t$ denoting transpose and~$(B\otimes C)\mathbin{\#}\xi=B\xi C^{\mathrm t}$, the operator in~\cite{HJK} is
\begin{equation*}
  \alpha(U\otimes1,1\otimes U^{\mathrm t})\mathbin{\#}\xi
     =\sum_{v,w}\alpha_{v,w}\,v(U)\xi w^{\rm rev}(U)=D_n\xi\,.
\end{equation*}
The isometric $*$-isomorphism~$\lambda(g)\mapsto\lambda(g^{-1})^{\op}$ from~$C^*_r(\F_r)$ to its opposite sends~$w(u^{-1})$ to~$w^{\rm rev}(u)^{\op}$, where~$u^{-1}=(u_1^{-1},\ldots,u_r^{-1})$. Thus~$\|d\|=\|\alpha(u\otimes1,1\otimes u^{-1})\|_{\min}$. For any~$R>0$ we may choose as the finite test set~$F$ all reduced words through length~$\ell$. Consequently
\begin{equation}\label{hjk}
  \sup_{R>0}\ \inf_{\substack{F\subset\C[\F_r]\\ F\ {\rm finite}}}\,
  \limsup_{n\to\infty}
  \sup_{\substack{\|\xi\|_2\le1,\ \|\xi\|\le R\\
       \tr_n(\xi^*P(U^{(n)}))=0\ (P\in F)}}
     \|D_n\xi\|_2
     \le \|\alpha(u\otimes1,1\otimes u^{-1})\|_{\min}\,.
\end{equation}
Indeed~\eqref{ao} bounds the inner supremum in the limit even with~$\|\xi\|\le R$ omitted. This proves the asserted inequality of~\cite[Conjecture~1.1]{HJK}. In fact, for~$r\ge2$ the left side equals the right side, as we show after the proof of Theorem~\ref{main}. For~$r=1$, the inequality~\eqref{hjk} follows directly by diagonalizing the single unitary. The matrix units are then eigenvectors, with eigenvalues bounded in modulus by the supremum of~$|\alpha|$ on the two-torus.

\subsection{Weak coarseness and the proof strategy}

A trace-preserving inclusion~$M\subset Q$ of tracial von Neumann algebras is \emph{weakly coarse} if~$L^2(Q)\ominus L^2(M)$ is weakly contained in the coarse bimodule~$L^2(M)\otimes L^2(M)$. Equivalently, the norm of~$\sum_j L_{x_j}R_{y_j}$ on this complement is at most~$\|\sum_j x_j\otimes y_j^{\op}\|_{\min}$ for every finite family~$x_j,y_j\in M$.

\begin{corollary}\label{random}
In either model, almost surely, for every free ultrafilter~$\omega$ on~$\N$, the embedding
\begin{equation*}
   M\longrightarrow\Q_\omega=\prod_\omega(M_n(\C),\tr_n),
       \qquad a_j\longmapsto[A_j^{(n)}]_\omega
\end{equation*}
is weakly coarse.
\end{corollary}

Hayes, Jekel and Kunnawalkam Elayavalli established the equivalence of the Haar case of Corollary~\ref{random} with Conjecture~1.1~\cite[Theorems~1.3 and~3.4]{HJK}. Here both follow from Theorem~\ref{main}. The conjugation action~$\xi\mapsto U_j\xi U_j^*$ on traceless matrices is covered by strong asymptotic freeness for tensor representations~\cite[Corollary~3]{BC}. In~\eqref{models} the two words need not be inverses of one another. In particular, a general~$D_n$ need not preserve the space of traceless matrices.

The proof separates two questions. How many singular values can escape the spatial spectrum from above, and where are their singular vectors? We start with the polynomial method of~\cite{CGTV}. For a fixed gap above~$\|d\|^2$, Section~\ref{sec:rank} bounds the expected number of eigenvalues of~$D_n^*D_n$ beyond the gap in the Gaussian model. To locate them we rotate the Gaussian input toward an independent copy. A smooth spectral cutoff has small finite differences in operator norm. Their ranks have bounded expectation, so the same estimates hold in mean square for the Hilbert--Schmidt norm. This controls the high Gaussian degrees of the cutoff. In low degrees, unitary invariance leaves only two kinds of operators. One vanishes on the orthogonal complement of short words, and the other has small operator norm there. Section~\ref{sec:loc} combines these facts in the localization estimate~\eqref{local}.

Section~\ref{sec:pass} transfers the norm bound~\eqref{gueedge} to Haar matrices and identifies the closed span of word vectors in a Hilbert space ultraproduct with~$L^2(M)$. The orthogonal complement contributes at most the spatial norm. This gives~\eqref{fixed} and identifies the limiting spectrum and the eventual outlier multiplicities (Corollary~\ref{outlier}).

By~\cite[Theorem~1.3(4)]{HJK}, the random Akemann--Ostrand estimate also implies the Peterson--Thom property. The distinction between weak coarseness and existentiality can be expressed as a question about the norm of a single matrix. For embeddings into matrix ultraproducts, Section~\ref{sec:criterion} characterizes existentiality by matching quadratic coefficients with norm bound one. With bound two and additional centering tests, the same criterion characterizes weak coarseness. Section~\ref{sec:obstruction} separates these properties by restricting the random embedding to a particular subgroup factor. Sections~\ref{sec:acl} and~\ref{sec:packing} return to the random model to study solution sets of nonlinear conditions.

The two conjectures in~\cite{HJK} have different answers. The companion paper~\cite{Sun} rules out existential embeddings of~$L(\F_r)$ into tracial matrix ultraproducts for~$r\ge2$. This answers Problem~U.10 of Kunnawalkam Elayavalli~\cite{Pet} negatively and refutes~\cite[Conjecture~1.2]{HJK}. Our norm estimates, coefficient criterion and packing bounds are independent of that obstruction. We combine the results at the end of Section~\ref{sec:packing}.

\section{Counting eigenvalues above the spatial edge}\label{sec:rank}

We first work with a single family~$X=X^{(n)}$ of independent GUE matrices. The normalized trace on operators on~$\HH_n$ assigns mass~$n^{-2}$ to each eigenvalue. Thus an error of order~$n^{-2}$ in a smooth trace estimate leaves room for a bounded number of exceptional eigenvalues. The size of this error will matter again when we locate their eigenvectors.

Write~$s=(s_1,\ldots,s_r)$ for a free standard semicircular family with~$\vN(s)=M$. Our normalization is
\begin{equation*}
    \E (X_i)_{ab}(X_j)_{cd}=n^{-1}\delta_{ij}\delta_{ad}\delta_{bc}\,.
\end{equation*}
Equivalently, in any real orthonormal basis of Hermitian matrices for the unnormalized Hilbert--Schmidt inner product, the coordinates are independent Gaussians of variance~$1/n$. For fixed polynomials~$p_j,q_j$ in self-adjoint variables, put
\begin{equation*}
    D_n=\sum_j L_{p_j(X)}R_{q_j(X)},\qquad
    d=\sum_j p_j(s)\otimes q_j(s)^{\op},\qquad
    T_n=D_n^*D_n,\quad T=d^*d\,.
\end{equation*}
Let~$c=\|T\|$ and let~$\tau_\otimes$ denote the product trace. We write~$\Tr_{\HH_n}$ for the ordinary trace of mass~$n^2$ and~$\|\cdot\|_{\HS}$ for its Hilbert--Schmidt norm. In particular, a rank-one orthogonal projection on~$\HH_n$ has Hilbert--Schmidt norm one.

\begin{lemma}\label{tight}
For each~$\eta>0$,
\begin{equation*}
    \sup_n \E\,\rank 1_{[c+\eta,\infty)}(T_n)<\infty\,.
\end{equation*}
\end{lemma}

\begin{proof}
We adapt the polynomial interpolation argument of Chen, Garza-Vargas, Tropp and van Handel~\cite{CGTV}. The point specific to the left--right action is the identity
\begin{equation}\label{twotraces}
    n^{-2}\Tr_{\HH_n}(L_aR_b)=\tr_n(a)\tr_n(b)\,.
\end{equation}
In our application both traces on the right use the same random family. Pairings that connect them are precisely the terms for which independence would give a different answer.

Let~$K_n=\max_i\|X_i\|$. There are constants~$K_0>2$ and~$\kappa>0$ such that
\begin{equation}\label{box}
    \Prob(K_n>u)\le e^{-\kappa n u^2}\qquad (u\ge K_0)\,.
\end{equation}
Indeed a $1/4$-net of the unit sphere in~$\C^n$ of cardinality at most~$9^{2n}$ controls the norm of each~$X_i$ by twice the maximum absolute quadratic form on the net. Each form has variance~$1/n$. Increase~$K_0$ if necessary and choose~$B>c+\eta$ so that~$0\le T_n\le B$ on~$\{K_n\le K_0\}$.

Let~$C_j(\cos\theta)=\cos(j\theta)$. For a constant~$A\ge1$ independent of~$j,n$, there is a polynomial~$P_j$ of degree at most~$A(j+1)$ with
\begin{equation}\label{wick}
    P_j(n^{-2})=\E\, n^{-2}\Tr_{\HH_n} C_j(T_n/B),\qquad
    P_j(0)=\tau_\otimes C_j(T/B)\,.
\end{equation}
To see this, expand by~\eqref{twotraces} and disregard empty traces. In a term with~$2m$ letters in~$h$ nonempty traces, let~$\gamma$ be the permutation of the trace cycles. Wick's formula gives a term for each pairing~$\pi$ of equal colors. The covariance identifies indices along the cycles of~$\gamma\pi$, so its power of~$n$ is
\begin{equation*}
        \#(\gamma\pi)-m-h\,,
\end{equation*}
where~$\#$ counts cycles. Each transposition in~$\pi$ splits a cycle or joins two. The exponent is therefore minus twice the number of joins. A pairing with no joins stays within the original cycles and is noncrossing in each one. Indeed the first chord cuts a cycle into two arcs, and a chord joining the arcs would force a join. Recursing on the arcs gives the converse as well. The constant coefficient is consequently the product of the semicircular moments. Odd terms vanish and~$m=O(j+1)$, proving~\eqref{wick}.

We next control~$P_j$ between the points~$n^{-2}$. On the norm box the normalized trace in~\eqref{wick} is bounded by one in absolute value. Outside the box it is bounded by~$[A_1(1+K_n)^{A_1}]^j$ for some~$A_1\ge1$. For~$n\ge A_2(j+1)^2$ with~$A_2$ large, this last bound is at most~$\exp(\kappa n K_n^2/2)$ there. Integrating~\eqref{box} gives a contribution~$O(e^{-\kappa n K_0^2/2})$. In particular~$|P_j(n^{-2})|\le2$ in this range.

Set~$N=\lceil A_3(j+1)^2\rceil$ and~$I=[0,N^{-2}]$, with~$A_3\ge A_2$. Markov's polynomial inequality and the mesh of the grid give
\begin{equation*}
   \|P_j'\|_I\le 2A^2(j+1)^2 N^2\|P_j\|_I,\qquad
   \|P_j\|_I\le 2+2N^{-3}\|P_j'\|_I\,.
\end{equation*}
Here the grid consists of~$0$ and~$n^{-2}$ for~$n\ge N$. Choose~$A_3$ so that~$4A^2(j+1)^2/N\le1/2$. Then~$\|P_j\|_I\le4$ and
\begin{equation}\label{cheb}
    |P_j(n^{-2})-P_j(0)|\le C(j+1)^6 n^{-2}\qquad(n\ge N)\,.
\end{equation}

Choose~$g\in C_c^\infty(\R)$ with~$0\le g\le1$, zero on~$[0,c]$ and one on~$[c+\eta,B]$. The cosine series of~$g(B\cos\theta)$ gives an expansion~$\sum_j b_j C_j(\cdot/B)$ on~$[-B,B]$ with rapidly decreasing coefficients. Truncation at~$\lfloor n^{1/4}\rfloor$ costs~$O(n^{-4})$ uniformly on this interval. For all retained indices, the tail estimate outside the box and~\eqref{cheb} apply once~$n$ is large. Since~$\sum_j|b_j|(j+1)^6<\infty$, we obtain
\begin{equation*}
    \E\, n^{-2}\Tr_{\HH_n} g(T_n)
         =\tau_\otimes g(T)+O(n^{-2})=O(n^{-2})\,.
\end{equation*}
On the box,~$\Tr_{\HH_n}g(T_n)$ dominates the desired rank. The remaining contribution is at most~$n^2\Prob(K_n>K_0)$.
\end{proof}

The same Wick count gives almost sure convergence of all normalized word traces to the moments of~$s$. In the variance the disconnected pairings cancel, and any pairing connecting the two traces contributes~$O(n^{-2})$. Summability and a countable intersection over words give the assertion.

\section{Localization in spaces of words}\label{sec:loc}

A bound on the rank alone gives no information about the position of the exceptional subspace. We use two features of the GUE model. The spectral cutoff varies smoothly under a Gaussian rotation of the input, and simultaneous unitary conjugation severely restricts the form of each polynomial in its Hermite expansion.

\subsection{Equivariant polynomial kernels}

Let~$W_{n,\ell}$ be the span of the words in~$X$ of length at most~$\ell$, including~$1$, and write~$\Pi_{n,\ell}$ for the orthogonal projection onto it. We take scalar inner products linear in the first variable. An operator-valued function~$J$ is equivariant if
\begin{equation*}
   J(UXU^*)=\operatorname{Ad}U\,J(X)\,(\operatorname{Ad}U)^{-1}
   \qquad (U\in\mathrm U(n))\,,
\end{equation*}
where~$\operatorname{Ad}U$ acts on~$\HH_n$ by conjugation.

\begin{lemma}\label{fft}
Fix~$\ell\ge0$. Suppose~$J_n$ is an equivariant polynomial of degree at most~$\ell$ in the real coordinates of~$X$, with values in the complex-linear operators on~$\HH_n$. If~$\sup_n\E\|J_n\|_{\HS}^2<\infty$, then
\begin{equation*}
      \|J_n(1-\Pi_{n,\ell})\|_{\op}\longrightarrow0
                  \quad\text{in probability}\,.
\end{equation*}
\end{lemma}

\begin{proof}
For an evaluated word~$p=p(X)$ and likewise~$q=q(X)$, put
\begin{equation*}
   A_{pq}\xi=p\,\tr_n(q^*\xi),\qquad
   B_{pq}\xi=n^{-1}p\,\xi q^*\,.
\end{equation*}
At each~$X$, the operator~$J_n(X)$ belongs to the span of these two families with~$|p|,|q|\le\ell$. Indeed, polarize each homogeneous part, complexify the Hermitian inputs to arbitrary matrices, and pair the output with a matrix~$b$ by~$\Tr(bJ_n(X)\xi)$. By Schur--Weyl duality~\cite{Weyl}, the resulting multilinear invariant is a sum of products of traces. In tensor notation the invariant contractions are permutations, with one trace for each cycle. If~$b$ and~$\xi$ occur in different cycles, the two cycles give~$\Tr(bp)\Tr(q^*\xi)$. If they occur in the same cycle, it gives~$\Tr(bp\xi q^*)$. The other cycles contribute scalars. Reversing a word in self-adjoint letters accounts for the adjoint on~$q$.

We need a bound on the coefficients in this span even though they may depend on~$X$. The word Gram matrix~$G_n=(\tr_n(p'^*p))_{p,p'}$ converges almost surely to a positive definite matrix. In the full Fock space model~\cite{VDN}, the highest homogeneous component of a word applied to the vacuum is its basis tensor, so a nonzero linear combination cannot vanish. With the unnormalized Hilbert--Schmidt inner product on operators, both families have Gram entries
\begin{equation*}
  \ip{A_{pq}}{A_{p'q'}}_{\HS}
     =\ip{B_{pq}}{B_{p'q'}}_{\HS}
     =\tr_n(p'^*p)\tr_n(q^*q')\,.
\end{equation*}
For the second equality use~\eqref{twotraces}. On the norm box the trace norms of the rank-one operators~$A_{pq}$ are bounded, whereas~$\|B_{pq}\|_{\op}=O_\ell(n^{-1})$. Hence the mixed Gram entries tend to zero. The joint Gram matrix is eventually bounded below almost surely by a fixed positive multiple of the identity.

The coefficient vector on this event has Euclidean norm at most~$C_\ell\|J_n\|_{\HS}$ and is therefore bounded in probability. Every~$A_{pq}$ kills~$W_{n,\ell}^{\perp}$, and the remaining finitely many terms have operator norms tending to zero in probability.
\end{proof}

\subsection{Gaussian rotations of the spectral cutoff}

Choose~$\eta>0$ and~$B$ as in Section~\ref{sec:rank}. Fix~$f\in C_c^\infty(\R)$ with~$0\le f\le1$, zero on~$(-\infty,c+\eta/2]$ and one on~$[c+\eta,B]$. Write~$H_n=f(T_n)$ and let~$J_{n,\ell}$ be its orthogonal projection in Gaussian~$L^2$ onto polynomials of degree at most~$\ell$, with values in the Hilbert space of Hilbert--Schmidt operators.

\begin{lemma}\label{smooth}
For each integer~$k\ge1$ there is a constant~$C_k$, independent of~$n,\ell$, such that
\begin{equation}\label{tail}
    \E\|H_n-J_{n,\ell}\|_{\HS}^2\le C_k(1+\ell)^{-k}\,.
\end{equation}
\end{lemma}

\begin{proof}
Take an independent copy~$G$ of~$X$ and set~$X_\theta=X\cos\theta+G\sin\theta$. Every~$X_\theta$ has the law of~$X$. For~$h>0$ define the finite difference
\begin{equation*}
   \Delta_h^k H_n=\sum_{j=0}^k(-1)^{k-j}\binom{k}{j}H_n(X_{jh})\,.
\end{equation*}
We estimate the norm and rank of this difference separately. Put~$K=\max_i\{\|X_i\|,\|G_i\|\}$. By differentiating the fixed polynomials, each derivative of~$T_n(X_\theta)$ of order at most~$k$ has operator norm at most~$C_k(1+K)^{a_k}$. The same kind of bound holds for the $k$th derivative of~$H_n(X_\theta)$. Indeed Fourier inversion reduces the claim to differentiating~$e^{iuT_n(X_\theta)}$. The formula
\begin{equation*}
   \frac{d}{d\theta} e^{iuT(\theta)}
      =iu\int_0^1 e^{iu(1-v)T(\theta)} T'(\theta)e^{iuvT(\theta)}\,dv
\end{equation*}
iterated~$k$ times costs at most a factor~$C_k(1+|u|)^k$ in addition to a polynomial in~$1+K$. This is integrable against~$|\widehat f(u)|\,du$. Integrating the derivative over~$[0,h]^k$ now gives
\begin{equation*}
   \|\Delta_h^k H_n\|_{\op}\le C_k h^k(1+K)^{b_k},\qquad
   \rank\Delta_h^k H_n\le\sum_{j=0}^k\rank H_n(X_{jh})\,.
\end{equation*}
On~$\{K\le K_0\}$, Lemma~\ref{tight} with gap~$\eta/2$ controls the expectation of the rank sum. On its complement use~$\rank H_n\le n^2$ and~\eqref{box}, which gives~$\sup_n n^2\E[(1+K)^{2b_k}1_{\{K>K_0\}}]<\infty$. Since the squared Hilbert--Schmidt norm is bounded by the rank times the squared operator norm, we obtain
\begin{equation}\label{noise}
      \sup_n \E\|\Delta_h^k H_n\|_{\HS}^2\le C_k h^{2k}\,.
\end{equation}

To read this estimate in Gaussian degrees, let~$a_{n,d}$ be the squared~$L^2$ norm of the degree-$d$ homogeneous Wiener chaos component of~$H_n$. Their sum is bounded uniformly in~$n$ by Lemma~\ref{tight}. Mehler's identity~\cite{Janson} gives
\begin{equation*}
   \E\ip{H_n(X_\theta)}{H_n(X_\varphi)}_{\HS}
     =\sum_{d\ge0}a_{n,d}\cos^d(\theta-\varphi)\,.
\end{equation*}
Let~$S_d$ be a sum of~$d$ independent symmetric signs, with~$S_0=0$. Since~$\cos^d\theta=\E e^{i\theta S_d}$, expanding the squared difference gives the exact identity
\begin{equation*}
     \E\|\Delta_h^k H_n\|_{\HS}^2
       =\sum_{d\ge0}a_{n,d}\,\E|e^{ihS_d}-1|^{2k}\,.
\end{equation*}
Divide by~$h^{2k}$ and let~$h\downarrow0$. Fatou's lemma,~\eqref{noise} and~$\E S_d^{2k}\ge(\E S_d^2)^k=d^k$ give~$\sum_d d^k a_{n,d}\le C_k$. Summing over~$d>\ell$ proves~\eqref{tail}.
\end{proof}

\subsection{Almost sure localization}

\begin{proposition}\label{edge}
For fixed~$D_n$ as in Section~\ref{sec:rank}, each~$\eta>0$ and every integer~$m\ge1$, there is a deterministic constant~$A_{\eta,m}$ such that almost surely, for every~$\ell\ge0$,
\begin{equation}\label{local}
  \limsup_{n\to\infty}
  \big\|1_{[c+\eta,\infty)}(T_n)(1-\Pi_{n,\ell})\big\|_{\op}
       \le A_{\eta,m}(1+\ell)^{-m}\,.
\end{equation}
In particular, almost surely
\begin{equation}\label{gueedge}
    \inf_{\ell\ge0}\limsup_{n\to\infty}\|D_n(1-\Pi_{n,\ell})\|_{\op}\le\|d\|\,.
\end{equation}
\end{proposition}

\begin{proof}
The Gaussian law and the filtration by polynomial degree are invariant under unitary conjugation. Thus the orthogonal projection defining~$J_{n,\ell}$ commutes with this action. Its equivariance holds everywhere, since for each fixed unitary it is a polynomial identity holding almost surely. Also~$\E\|J_{n,\ell}\|_{\HS}^2\le\E\|H_n\|_{\HS}^2$ is uniformly bounded. Set~$F_{n,\ell}=\|H_n(1-\Pi_{n,\ell})\|_{\op}$. For fixed~$\ell$, Lemma~\ref{fft} controls the polynomial part, while~\eqref{tail} with~$k=2m$ controls the remainder. For~$a>0$ this gives
\begin{equation}\label{median}
   \limsup_n\Prob\{F_{n,\ell}>a\}
       \le\frac{4 C_{2m}}{a^2(1+\ell)^{2m}}\,.
\end{equation}
Choose~$a=A_{\eta,m}(1+\ell)^{-m}$ so that the right side is less than~$1/4$.

We pass from this probability estimate to an almost sure bound with~$\ell$ fixed. Restrict to the norm box and to the set where the smallest word Gram eigenvalue is at least half its positive limit. These restrictions hold eventually almost surely. On this set~$F_{n,\ell}$ is Lipschitz, with constant independent of~$n$, for the distance
\begin{equation*}
    \Big(\sum_i\Tr((X_i-Y_i)^2)\Big)^{1/2}\,.
\end{equation*}
Indeed this distance dominates each matrix operator norm difference. Telescoping and the Fourier formula above control~$H_n$ in operator norm. If~$V$ is the column map of the words, then~$\Pi_{n,\ell}=V(V^*V)^{-1}V^*$. Telescoping controls~$V$, and the uniform bounds on~$V$ and the inverse Gram matrix give the claimed control of~$\Pi_{n,\ell}$.

Take a real Lipschitz extension with the same constant by the McShane formula. By~\eqref{median} its median is at most~$a$ for all large~$n$. Gaussian concentration with variance~$1/n$ bounds the probability that the extension exceeds~$a+u$ by~$2e^{-c_\ell n u^2}$ for each~$u>0$. Borel--Cantelli and a countable sequence~$u\downarrow0$ give~$\limsup_n F_{n,\ell}\le a$ almost surely, simultaneously for all integer~$\ell$.

On the norm box,~$P_n=1_{[c+\eta,\infty)}(T_n)$ satisfies~$P_n H_n=P_n$ and~$T_n\le(c+\eta)1+B P_n$. The first identity proves~\eqref{local}. The second gives
\begin{equation*}
  \limsup_n\|D_n(1-\Pi_{n,\ell})\|_{\op}^2
      \le c+\eta+B A_{\eta,m}^2(1+\ell)^{-2m}\,.
\end{equation*}
Let~$\ell\to\infty$ and then take a sequence~$\eta\downarrow0$.
\end{proof}

Taking adjoints in~\eqref{local} shows that every unit vector in the upper spectral subspace lies close to the word space. The estimate concerns a fixed positive gap and takes the matrix-size limit first. It gives no uniform rate as the gap closes.

\section{The Haar model and the limiting norm}\label{sec:pass}

\subsection{Changing generators}

The passage to Haar unitaries uses two different approximations. We need operator norm control of the coefficients acting on a test matrix. For the finitely many vectors spanning a word space, convergence in normalized~$2$-norm suffices. This distinction allows us to invert a continuous function of a semicircular variable even though its inverse has a discontinuity.

Let~$F_{\rm sc}$ be the standard semicircle distribution function and put~$\phi(x)=\exp(2\pi i F_{\rm sc}(x))$. Then~$u_j=\phi(s_j)$ are free Haar unitaries, and~$\vN(u)=\vN(s)$ by measurable inversion off a null set. We use the ordered eigenvalue coupling of Collins and Male~\cite[Section~3]{CM}. For each generator and size choose a Haar basis and, independently of it, ordered GUE eigenvalues and ordered Haar eigenangles in~$[0,2\pi)$. Use this same basis to form~$X_j^{(n)}$ and~$U_j^{(n)}$, taking independent data across generators and sizes. The marginals are correct by unitary invariance.

Almost surely both lists of angles, the Haar angles and~$2\pi F_{\rm sc}$ of the GUE eigenvalues, converge in empirical law to the uniform law on~$[0,2\pi]$. For Haar unitaries use almost sure moment convergence~\cite[Theorem~2.3]{HJK} and the fact that the cut has zero limiting mass. For GUE use Section~\ref{sec:rank}. The empirical distribution functions converge uniformly because the limit is continuous. Bounding the distribution function and its left limit at the $k$th order statistic shows that both lists are uniformly within~$o(1)$ of~$(2\pi k/n)_{k=1}^n$, even in the presence of ties. Thus
\begin{equation}\label{coupling}
    \max_{j\le r}\|U_j^{(n)}-\phi(X_j^{(n)})\|\longrightarrow0
             \qquad\text{almost surely}\,.
\end{equation}
In particular~$(X,U)$ converges jointly in moments to~$(s,u)$, by uniform polynomial approximation of~$\phi$ on the eventual norm box.

\begin{corollary}\label{haaredge}
For the Haar model, almost surely for every left--right polynomial,
\begin{equation}\label{haartail}
   \inf_{m\ge0}\limsup_n\|D_n(1-\Pi^U_{n,m})\|_{\op}\le\|d\|\,,
\end{equation}
where~$\Pi^U_{n,m}$ uses reduced words in~$U,U^*$ and~$d$ is evaluated at~$u$.
\end{corollary}

\begin{proof}
Write~$\Pi^X_{n,\ell}$ for the GUE word projection. For each fixed~$\ell$,
\begin{equation}\label{transfer}
    \inf_m\limsup_n\|\Pi^X_{n,\ell}(1-\Pi^U_{n,m})\|_{\op}=0\,.
\end{equation}
Indeed every word of length at most~$\ell$ in~$s$ admits~$2$-norm approximation by a Laurent polynomial in~$u$. Joint convergence transfers the errors of these finitely many approximations to the matrix model. For the column map~$V$ of the GUE words, this makes~$\|(1-\Pi^U_{n,m})V\|$ small for sufficiently large fixed~$m$ and then large~$n$. The inverse Gram bound and the adjoint of the column projection formula give~\eqref{transfer}.

Work on the common event for~\eqref{gueedge} with coefficients in~$\mathbb Q+i\mathbb Q$, extending to arbitrary coefficients as below. Given~$\eps>0$, approximate~$\phi$ uniformly by a polynomial on~$[-K_0,K_0]$. By~\eqref{coupling} and telescoping, the resulting GUE operator~$\widetilde D_n$ and its spatial counterpart~$\tilde d$ can be chosen so that
\begin{equation*}
   \limsup_n\|D_n-\widetilde D_n\|_{\op}\le\eps,\qquad
   \|d-\tilde d\|\le\eps\,.
\end{equation*}
First choose~$\ell$ by~\eqref{gueedge} so that~$\limsup_n\|\widetilde D_n(1-\Pi^X_{n,\ell})\|_{\op}\le\|\tilde d\|+\eps$. Inserting~$1=(1-\Pi^X_{n,\ell})+\Pi^X_{n,\ell}$ to its right gives
\begin{align*}
  \|D_n(1-\Pi^U_{n,m})\|_{\op}
  &\le \|D_n-\widetilde D_n\|_{\op}
     +\|\widetilde D_n(1-\Pi^X_{n,\ell})\|_{\op}\\
  &\quad+\|\widetilde D_n\|_{\op}
                \|\Pi^X_{n,\ell}(1-\Pi^U_{n,m})\|_{\op}\,.
\end{align*}
The last term has arbitrarily small upper limit by~\eqref{transfer}, since~$\widetilde D_n$ is eventually bounded. Letting~$\eps\downarrow0$ proves~\eqref{haartail}.

In both models a single event suffices. Take the countable intersection for polynomials with rational real and imaginary coefficients, moment convergence and the eventual norm bound. Approximation of coefficients is uniform in the word cutoff because the complementary projections are contractions. The resulting Haar estimate concerns the Haar sequence alone and is measurable by this countable reduction.
\end{proof}

\subsection{The two summands of the Hilbert space limit}

\begin{proof}[Proof of Theorem~\ref{main}]
Fix a realization on the common event above and use~$A,a$ for either pair~$X,s$ or~$U,u$. Let~$\omega$ be any free ultrafilter on~$\N$. In the Hilbert space ultraproduct~$\mathcal K_\omega=\prod_\omega\HH_n$, the map
\begin{equation*}
        p(a)\longmapsto [p(A^{(n)})]_\omega
\end{equation*}
extends by moment convergence to an isometry of~$L^2(M)$ onto the closed span of the word vectors. Denote this subspace by~$\mathcal K_0$. It reduces~$D_\omega=[D_n]_\omega$ because both~$D_n$ and~$D_n^*$ take each fixed word to fixed linear combinations of words. The restriction to~$\mathcal K_0$ is~$D_M$. For each fixed~$\ell$ the word Gram matrices have invertible limits, using reduced words in the Haar case. The column projection formula therefore gives
\begin{equation}\label{split}
  D_\omega=D_M\oplus D_\perp,\qquad
  [\Pi_{n,\ell}]_\omega=\Pi_\ell\oplus0
     \quad\text{on }\mathcal K_0\oplus\mathcal K_0^\perp\,.
\end{equation}
Taking almost maximizing unit vectors identifies the norm of an operator ultraproduct with the ultralimit of the norms. Thus for fixed~$\ell$,
\begin{equation*}
 \lim_{n\to\omega}\|D_n(1-\Pi_{n,\ell})\|_{\op}
   =\max\{\|D_M(1-\Pi_\ell)\|,\|D_\perp\|\}\,.
\end{equation*}
The first term decreases with $\ell$, while the second is independent of the cutoff. By~\eqref{gueedge} and~\eqref{haartail} we have
\begin{equation}\label{upper}
   \|D_\perp\|\le\|d\|,\qquad
   \inf_{\ell\ge0}\|D_M(1-\Pi_\ell)\|\le\|d\|\,.
\end{equation}
The space~$\mathcal K_\omega$ contains unit vectors with no representative bounded in matrix norm. For example,~$[\sqrt n\,e_{11}]_\omega$ is orthogonal to every uniformly bounded sequence.

Since~$\Pi_\ell$ increases strongly to~$1$ and has finite rank, the infimum in~\eqref{upper} is the essential norm~$\|D_M\|_{\ess}$. Indeed~$D_M\Pi_\ell$ is compact and~$\|K(1-\Pi_\ell)\|\to0$ for every compact~$K$. For the reverse inequality we use~$r\ge2$. With two distinct free generators~$g_1,g_2$ put~$v_j=\lambda(g_1^jg_2^j)$. This orthonormal sequence satisfies
\begin{equation}\label{mix}
       \tau(v_j^*xv_j y)\longrightarrow\tau(x)\tau(y)
                \qquad(x,y\in M)\,.
\end{equation}
For a fixed nonidentity group element~$g$, the length of~$g_2^{-j}g_1^{-j}g g_1^jg_2^j$ tends to infinity. If~$g$ is a power of~$g_1$ this follows from the outer powers of~$g_2$. Otherwise, removing the initial and terminal powers of~$g_1$ in~$g$ leaves a nonempty word and only bounded cancellation with~$g_1^{\pm j}$. This proves~\eqref{mix} on the group ring, and the general case follows by~$2$-norm approximation.

Apply~\eqref{mix} to the left--right expansion of~$(D_M^*D_M)^p$. Compact operators have vanishing diagonal coefficients on~$(v_j)$, so the norm in the Calkin algebra gives
\begin{equation*}
    \tau_\otimes((d^*d)^p)
       =\lim_j\ip{(D_M^*D_M)^p v_j}{v_j}
       \le\|D_M\|_{\ess}^{2p}\,.
\end{equation*}
Taking~$2p$th roots and using faithfulness of the product trace proves~$\|d\|\le\|D_M\|_{\ess}$. Thus the norm of the first summand of~$D_\omega(1-[\Pi_{n,\ell}]_\omega)$ dominates that of the second for every~$\ell$, including~$\ell=-1$. The resulting ultralimit is independent of~$\omega$, which proves the ordinary limits.
\end{proof}

\paragraph{Sharpness with a matrix norm bound.}
In the Haar case take~$u_i=\lambda(g_i)$. The long words in~\eqref{mix} also show that the original order of quantifiers in~\eqref{hjk} gives exactly~$\|d\|$. Suppose~$d\ne0$ and put~$T_M=D_M^*D_M$, $T=d^*d$. For an integer~$p\ge1$, let~$\zeta_j=T_M^p v_j$. By~\eqref{mix},
\begin{equation*}
     \|\zeta_j\|_2^2\longrightarrow\tau_\otimes(T^{2p})>0,\qquad
     \|D_M\zeta_j\|_2^2\longrightarrow\tau_\otimes(T^{2p+1})\,.
\end{equation*}
The sum of the absolute coefficients of the group polynomial~$\zeta_j$ is bounded by a constant~$B_p$ independent of~$j$, since each term is a fixed left and right translate of~$v_j$.

For a finite test set~$F$, let~$\ell$ bound all word lengths in~$F$. Every word in~$\zeta_j$ has length at least~$2j-O_p(1)$. Hence~$\Pi_\ell\zeta_j=0$ for all sufficiently large~$j$. Evaluate~$\zeta_j$ at~$U^{(n)}$ and subtract its projection by~$\Pi_{n,\ell}$. The subtracted term tends to zero even in matrix operator norm, since its finitely many word coefficients tend to zero by Gram convergence. Normalize the difference in~$2$-norm. For all large~$n$ the resulting matrix is admissible in~\eqref{hjk} with~$R=4B_p/\tau_\otimes(T^{2p})^{1/2}$, independent of~$F$. By moment convergence its image has limiting~$2$-norm~$\|D_M\zeta_j\|_2/\|\zeta_j\|_2$. Letting~$j\to\infty$ gives the lower bound~$(\tau_\otimes(T^{2p+1})/\tau_\otimes(T^{2p}))^{1/2}$ for every~$F$. As~$p\to\infty$ this tends to~$\|d\|$. Indeed successive moment ratios increase by log-convexity, and their geometric means tend to~$\|T\|$ by faithfulness.

\subsection{Spectral gaps and multiplicities}

The decomposition~\eqref{split} distinguishes the two spectra exactly. The complementary summand sees the entire spatial spectrum, while all spectral points outside it come from $L^2(M)$.

\begin{corollary}\label{outlier}
On the event of Theorem~\ref{main} put $T_n=D_n^*D_n$, $T_M=D_M^*D_M$ and $T=d^*d$. Then
\begin{equation*}
   \sigma_{\ess}(T_M)=\sigma(T),\qquad
   \sigma(T_n)\longrightarrow\sigma(T_M)
                       \quad\text{in Hausdorff distance}.
\end{equation*}
For every interval $I$ disjoint from $\sigma(T)$ with $\partial I\cap\sigma(T_M)=\varnothing$, eventually
\begin{equation*}
   \rank 1_I(T_n)=\rank 1_I(T_M)<\infty\,.
\end{equation*}
In particular this holds for $I=(b,\infty)$ if $b>\|d\|^2$ and $b\notin\sigma(T_M)$. Moreover $\sigma(D_\perp^*D_\perp)=\sigma(T)$ in~\eqref{split} for every free $\omega$.
\end{corollary}

\begin{proof}
Let $\pi$ be the quotient by the compact operators, and write $T_\perp=D_\perp^*D_\perp$ in~\eqref{split}. For each polynomial $p$, the operators $p(T_n)$ are again of the form~\eqref{models}. In the ultraproduct, $\mathcal K_0$ reduces $[p(T_n)]_\omega$, with restriction $p(T_\perp)$ on $\mathcal K_0^\perp$. Thus~\eqref{upper} and~\eqref{ao} give
\begin{equation*}
    \|p(T_\perp)\|\le\|p(T)\|=\|p(\pi(T_M))\|\,.
\end{equation*}
Uniform approximation on a common compact interval gives this comparison for continuous functions. Separating points from closed sets yields
\begin{equation*}
    \sigma(T_\perp)\subseteq\sigma(T)=\sigma_{\ess}(T_M)\,.
\end{equation*}

In fact $\sigma(T_\perp)=\sigma(T)$. By~\eqref{twotraces} and moment convergence, the empirical spectral measures of $T_n$, normalized by $n^2$, converge weakly to the law of $T$ under the product trace. Its support is $\sigma(T)$ by faithfulness. For $\lambda\in\sigma(T)$ and fixed $j\ge1$, the spectral subspace for $(\lambda-1/j,\lambda+1/j)$ therefore has dimension at least $c_j n^2$ eventually, for some $c_j>0$. It contains a unit vector orthogonal to all words through length $j$, since their number is independent of $n$. Let $j$ increase sufficiently slowly with $n$. The resulting vectors represent a unit eigenvector of $T_\perp$ at $\lambda$.

For every continuous $f$ on the common compact interval containing the spectra, $\|f(T_n)\|\to\|f(T_M)\|$ by~\eqref{fixed} at $\ell=-1$ and polynomial approximation. Applying this first to the distance from $\sigma(T_M)$ rules out spectral points staying away from that set. Conversely, functions supported in arbitrarily small neighborhoods of any point of $\sigma(T_M)$ and equal to one there force the matrix spectra to meet those neighborhoods eventually. A finite cover gives Hausdorff convergence.

For each fixed $I$ as stated, the boundary stays a positive distance from both $\sigma(T_M)$ and, eventually, $\sigma(T_n)$. Choose a continuous cutoff that agrees with $1_I$ on these spectra. Its image in the Calkin algebra vanishes, so $1_I(T_M)$ is a compact projection. By~\eqref{split} and the spectral inclusion above, along every free ultrafilter we have
\begin{equation*}
    [1_I(T_n)]_\omega=1_I(T_M)\oplus0\,.
\end{equation*}
If the limiting rank is $q$, a subsequence of ranks above $q$ would give $q+1$ orthonormal vectors in this range for an ultrafilter containing the subsequence. Smaller ranks on a subsequence would preclude even $q$ such vectors, since projecting representatives onto the finite-dimensional ranges gives Gram matrices converging along the ultrafilter to $I_q$. This proves eventual equality.
\end{proof}

\subsection{Weak coarseness}

\begin{proof}[Proof of Corollary~\ref{random}]
Fix a free~$\omega$ after fixing the realization. The tracial ultraproduct~$\Q_\omega$ uses sequences bounded in matrix operator norm, modulo sequences tending to zero in~$2$-norm along~$\omega$. Its~$L^2$ space embeds canonically into~$\mathcal K_\omega$, and moment convergence identifies the algebra generated by~$[A^{(n)}]_\omega$ with~$M$. In this identification~$\mathcal K_0=L^2(M)$. Restricting~\eqref{upper} to~$L^2(\Q_\omega)\ominus L^2(M)$ gives the spatial norm bound for polynomial coefficients, hence for coefficients in~$C^*(a)$ by norm approximation.

In the Gaussian case identify the free group generators with~$u_j=\phi(s_j)$. With these generators~$C^*_r(\F_r)\subset C^*(a)$ in either model. To pass to~$M$ apply Haagerup's normal unital completely positive multipliers~\cite{Haag}
\begin{equation*}
         m_t(\lambda(g))=e^{-t|g|}\lambda(g)\qquad(t>0)\,.
\end{equation*}
The length-$j$ part of~$m_t(x)$ has norm at most~$(j+1)e^{-tj}\|x\|_2$ by Haagerup's inequality. Hence~$m_t(M)\subset C^*_r(\F_r)$, and~$m_t(x)\to x$ in~$2$-norm. The maps~$m_t\otimes m_t^{\op}$ are contractive for the minimal tensor norm. On~$L^2(\Q_\omega)$ the corresponding left and right multiplications converge strongly, first on bounded vectors by~$2$-norm convergence and then by uniform boundedness. This proves the required inequality on~$M\odot M^{\op}$.
\end{proof}

The same argument shows that the diagonal inclusion~$M\subset M^\omega$ is weakly coarse. Indeed a bounded sequence representing a vector orthogonal to~$M$ has projection onto each fixed word space tending to zero along~$\omega$. Apply~$\inf_\ell\|D_M(1-\Pi_\ell)\|=\|d\|$ and then the multipliers above. This recovers the diagonal bound recalled in~\cite[Section~3]{HJK}.

\section{Quadratic coefficients and existential embeddings}\label{sec:criterion}

A trace-preserving inclusion~$M\subset Q$ is \emph{existential} if the joint $*$-moments of any finite tuple in~$Q$ with parameters from~$M$ can be approximated on each finite list of words by tuples in~$M$ with the same operator norm bounds. When~$M$ has separable predual, this is equivalent to requiring that every separable intermediate algebra embed into~$M^\omega$ over the diagonal copy of~$M$. In one direction take representatives with the given bounds. In the other, approximate successively longer finite lists of moments of countable generating tuples, keeping generators of~$M$ fixed. The resulting tuples in~$M^\omega$ have the prescribed joint law. Faithfulness of the traces extends the polynomial identification to a normal embedding by the tracial GNS construction.

We compare existentiality with weak coarseness by testing a single unitary at each matrix level. Write~$E_N$ for trace-preserving conditional expectation onto a von Neumann subalgebra~$N$.

\begin{definition}\label{rc}
For~$C\ge1$, let~$R_C(M,Q)$ denote the following property. For every~$k\ge1$, put~$N=M_k(M)$ and~$P=M_k(Q)$ with normalized traces. Given a unitary~$Y\in P$ satisfying~$E_N(Y)=0$, a finite set~$\mathcal F\subset N\times N$ and~$\eps>0$, there is~$Z\in N$ with~$\|Z\|\le C$ such that
\begin{equation}\label{coef}
  |\tau_P(Y^*aYb)-\tau_N(Z^*aZb)|<\eps
                  \qquad ((a,b)\in\mathcal F)\,.
\end{equation}
Write~$R_C^0(M,Q)$ if one can also require $|\tau_N(aZ)|<\eps$ for all~$a$ in any prescribed finite subset of~$N$.
\end{definition}

\Needspace{8\baselineskip}
\begin{theorem}\label{criterion}
Let~$M=L(\F_r)$ with~$2\le r<\infty$ and let~$M\subset Q$ be an embedding into a tracial matrix ultraproduct $Q=\prod_\omega(M_{n_j}(\C),\tr_{n_j})$ with $n_j\to_\omega\infty$.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item The inclusion is existential if and only if~$R_1$ holds, equivalently if and only if~$R_1^0$ holds.
\item The inclusion is weakly coarse if and only if~$R_2^0$ holds, equivalently if and only if~$R_C^0$ holds for some finite~$C\ge1$. In particular weak coarseness implies~$R_2$.
\item For~$r=2$ there exists a weakly coarse embedding that fails~$R_1$.
\end{enumerate}
\end{theorem}

The superscript in part \textup{(2)} keeps the approximating vector orthogonal to the diagonal copy in an ultrapower. At norm one there is a different source of information. The test~$a=b=1$ forces a matching contraction to be unitary in the limit. Its columns can then encode multiplication.

\subsection{Encoding multiplication}

For separable~$M$, diagonalizing~\eqref{coef} on a countable~$2$-dense subset of the unit ball of~$N$ gives an exact match~$Z\in N^\omega=M_k(M^\omega)$ of norm at most~$C$. The uniform norm bound gives continuity in~$a,b$ on bounded sets. Under~$R_C^0$ the match also satisfies~$E_N(Z)=0$. Conversely such matches give the finite approximations by taking bounded lifts. One may truncate the absolute value in the polar decomposition at~$C$ to obtain the required bound.

\begin{lemma}\label{encode}
Suppose~$M$ has separable predual and~$M\subset Q$ for a tracial matrix ultraproduct as in Theorem~\ref{criterion}. If~$R_1(M,Q)$ holds then the inclusion is existential.
\end{lemma}
\begin{proof}
Fix finitely many unitaries of~$Q$ and finitely many unitary parameters in~$M$. To match finitely many moments, make a finite list~$y_0=1,y_1,\ldots,y_m$ containing the letters, adjoints and all prefix products needed, with relations~$y_i y_j=y_l$ for those products and inverse relations. It suffices to solve these relations in~$M^\omega$ with the correct traces and the prescribed parameters. Indeed, countably many unitaries generate each separable intermediate algebra, so the preceding diagonal argument applies.

We center the list by a unitary~$u\in Q$ with~$E_M(uy_i)=0$ for each~$i$. Take a countable~$2$-dense subset of the unit ball of~$M$ and choose contractive matrix representatives for these tests and unitary lifts of the~$y_i$. For bounded deterministic matrices~$A$ and Haar~$U$ one has~$\E|\tr_n(UA)|^2=\|A\|_2^2/n^2$. At coordinate~$j$ use $n=n_j$. Testing the first~$n$ elements against all~$uy_i$ gives an expected sum of squared errors at most $(m+1)/n$, which tends to zero along~$\omega$. A deterministic choice therefore gives~$u$.

Form a single block diagonal unitary~$Y$ of some size~$k$ over~$Q$. Use the singleton blocks~$w_i=uy_i$ and for every designated relation~$y_i y_j=y_l$ use the block
\begin{equation}\label{block}
             2^{-1/2}
             \begin{pmatrix}w_i&w_l\\w_0&-w_j\end{pmatrix}\,.
\end{equation}
The two columns are orthonormal because~$w_i^*w_l=w_0^*w_j$. All entries are centered over~$M$.

By~$R_1$ and separability there is a contraction~$Z\in M_k(M^\omega)$ matching~\eqref{coef} exactly for all~$a,b\in M_k(M)$. The choice~$a=b=1$ implies~$Z$ is unitary by faithfulness of the trace. For any finite families~$a_i,b_i\in N$, expansion and cyclicity give
\begin{equation*}
   \Big\|\sum_i a_i Z b_i\Big\|_2^2
   =\sum_{i,j}\tau(Z^*a_i^*a_j Z b_j b_i^*)
   =\Big\|\sum_i a_i Y b_i\Big\|_2^2\,.
\end{equation*}
Thus all zero entries, repetitions and linear relations in~\eqref{block} persist, since matrix units isolate and relocate each entry. Write~$z_i$ for the singleton blocks of~$Z$. They are unitaries. For every designated parameter~$y_i=a\in M$, the equality~$z_i=z_0a$ persists as well. Column orthogonality now implies~$z_i^*z_l=z_0^*z_j$, hence
\begin{equation*}
          (z_0^*z_i)(z_0^*z_j)=z_0^*z_l\,.
\end{equation*}
The traces of~$z_0^*z_i$ match those of~$y_i$ by~\eqref{coef} with matrix units. This proves the required finite matching.
\end{proof}

An existential embedding gives~$R_1^0$ by embedding the separable algebra generated by~$M$ and the entries of~$Y$ into~$M^\omega$ over~$M$ and amplifying. This and Lemma~\ref{encode} prove Theorem~\ref{criterion}\textup{(1)}.

\subsection{Realizing coarse coefficients}

\begin{proposition}\label{two}
If~$M=L(\F_r)\subset Q$ is weakly coarse, then~$R_2^0(M,Q)$ holds.
\end{proposition}
\begin{proof}
Fix~$k,N,P,Y$ as in Definition~\ref{rc}. The inclusion~$N\subset P$ is weakly coarse. Indeed its left--right representation is the amplification of the representation for~$M\subset Q$ by the left and right matrix units on~$L^2(M_k)$. The spatial tensor norm inequality is preserved under this finite matrix amplification.

Let~$\HH=L^2(N)\otimes L^2(N)$ with the outer bimodule actions. There is a net of vectors~$\xi$ in finite sums of~$\HH$ with
\begin{equation*}
     \ip{a\xi b}{\xi}\ \longrightarrow\ \tau_P(Y^*aYb)
                         \quad(a,b\in N)\,.
\end{equation*}
Indeed the functional of~$Y$ is a state on~$N\otmin N^{\op}$. Vector states of a faithful representation have weak-star dense convex hull in the state space by separation, and direct sums implement convex combinations. We can approximate these vectors by finite sums of simple tensors of bounded elements.

Define positive densities~$h_\xi,k_\xi\in L^1(N)$ by~$\tau_N(ah_\xi)=\ip{a\xi}{\xi}$ and~$\tau_N(bk_\xi)=\ip{\xi b}{\xi}$. They tend weakly in~$L^1$ to~$1,1$, since~$Y$ is unitary. By taking finite convex combinations of the joint profiles of the two densities and the prescribed coefficients, we may assume~$\|h_\xi-1\|_1+\|k_\xi-1\|_1\to0$. This uses $(L^1(N))^*=N$ and Hahn--Banach, with square roots of the convex weights on direct summands.

Put~$g(t)=\max(1,t)^{-1/2}$ for~$t\ge0$ and~$\eta=g(h_\xi)\xi g(k_\xi)$. The estimate
\begin{equation*}
  \|(1-g(h_\xi))\xi\|_2^2
     =\tau_N((\sqrt{h_\xi}-1)_+^2)\le\|h_\xi-1\|_1
\end{equation*}
and its right-hand analogue show that the coefficients change arbitrarily little. Since the two actions commute and the right multiplier is contractive, $h_\eta\le g(h_\xi)^2 h_\xi\le1$. Likewise~$k_\eta\le1$.

Write~$\eta=(\sum_j a_{ij}\otimes b_{ij})_i$. In a tracial free product of~$N$ with a family of free standard circulars~$c_i$ of variance one put~$Z=\sum_{i,j}a_{ij}c_i b_{ij}$. Then
\begin{equation}\label{circular}
   E_N(Z)=0,\qquad \tau(Z^*a Zb)=\ip{a\eta b}{\eta},\qquad
   \|Z\|\le \|h_\eta\|^{1/2}+\|k_\eta\|^{1/2}\,.
\end{equation}
The first two identities follow by freeness. For the norm bound, use the full Fock module over~$N$ on two disjoint families of copies of the coarse correspondence, with distinguished vector~$1\otimes1$ and~$N$-valued inner product (linear in the second variable) $\langle a\otimes b,c\otimes d\rangle_N=b^*\tau_N(a^*c)d$. Write~$\ell_i,m_i$ for the corresponding creation operators. Then~$\ell_i^*a\ell_j=m_i^*a m_j=\delta_{ij}\tau_N(a)1$, with mixed contractions zero. The operators~$\ell_i+m_i^*$ have the circular joint law free from~$N$. Expansion against the vacuum gives precisely the noncrossing pairings of opposite adjoint signs with matching indices, applying~$\tau_N$ inside each pair. Writing~$Z=C+D$ for the creation and annihilation parts in this model, we get
\begin{align*}
   C^*C&=\sum_{i,j,l} b_{ij}^*\tau_N(a_{ij}^*a_{il})b_{il}=k_\eta\,,\\
   DD^*&=\sum_{i,j,l} a_{ij}\tau_N(b_{ij}b_{il}^*)a_{il}^*=h_\eta\,.
\end{align*}
The tracial GNS representation can only decrease the norm. This proves~\eqref{circular}.

Finally, Popa's free independence theorem~\cite[Theorem~2.1]{Popa}, applied to the constant sequence of factors~$N$ over the scalars, gives in~$N^\omega$ a unitary conjugate of the diagonal~$N$ free from~$N$. The conjugate contains the required circular family since~$\F_r$ contains a free subgroup of countably infinite rank and~$1_k\otimes M\subset N$. We thus obtain~$Z$ in~$N^\omega$ with norm at most two. Bounded lifts give~$R_2^0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{criterion}\textup{(2)}]
It remains to prove the converse for~$R_C^0$. Given a contraction~$y\in Q$ with~$E_M(y)=0$, form the unitary
\begin{equation*}
   Y=\begin{pmatrix}1&0\\0&u\end{pmatrix}
     \begin{pmatrix} y&(1-yy^*)^{1/2}\\(1-y^*y)^{1/2}&-y^*\end{pmatrix}
     \begin{pmatrix}1&0\\0&v\end{pmatrix}\,.
\end{equation*}
The middle matrix is unitary by~$y(1-y^*y)^{1/2}=(1-yy^*)^{1/2}y$. The Haar averaging argument in Lemma~\ref{encode} applies to any finite list of bounded elements, since only uniform norm bounds entered the second moment estimate. Choose~$u$ centering the lower left entry. Then apply it to adjoints to choose~$v$ centering the entire second column. Thus~$Y$ is centered over~$M_2(M)$.

The upper left entry~$z$ of an exact match in~$M_2(M^\omega)$ satisfies~$E_M(z)=0$. Taking both test matrices supported in the upper left corner gives~$\tau(z^*azb)=\tau_Q(y^*ayb)$ for all~$a,b\in M$. Expanding squared norms and using weak coarseness of the diagonal inclusion from Section~\ref{sec:pass}, we obtain
\begin{equation*}
   \Big\|\sum_j a_j y b_j\Big\|_2
   =\Big\|\sum_j a_j z b_j\Big\|_2
   \le \Big\|\sum_j a_j\otimes b_j^{\op}\Big\|_{\min}\|y\|_2\,.
\end{equation*}
Scaling and density of bounded centered vectors finish the proof.
\end{proof}

A standard circular element has~$2$-norm one and operator norm two. Spectral truncation of its absolute value at one strictly decreases its~$2$-norm, already changing the coefficient~$a=b=1$. The next example shows that a different construction cannot give norm one for all weakly coarse embeddings.

\section{A weakly coarse embedding that is not existential}\label{sec:obstruction}

We construct an inclusion of two free group factors. Malnormality of the subgroup makes the complementary bimodule a direct sum of coarse bimodules. A relation involving a symmetry in the larger factor obstructs existentiality. To detect the obstruction we use a second matrix model of the smaller factor, in which a volume estimate excludes even approximate solutions. A symmetry means a self-adjoint unitary.

Put
\begin{equation*}
   G=\langle a,b\mid a^2=1\rangle,\quad
   x=ab^{-1},\qquad y=b^4ab^{-6},\qquad H=\langle x,y\rangle\,.
\end{equation*}
Let~$C_2$ be the group of order two and~$\Gamma=(C_2\times\Z)*\Z$ with~$a$ generating the order-two summand and~$b$ generating the final free factor. Regard~$G$ as the subgroup generated by~$a,b$.

\begin{lemma}\label{mal}
The group~$H$ is free on~$x,y$ and is malnormal in~$\Gamma$, that is, $H\cap gHg^{-1}=\{1\}$ for every~$g\in\Gamma\setminus H$.
\end{lemma}
\begin{proof}
First work in~$G$. Use a graph with vertices~$0,1,\ldots,6$, directed~$b$-edges~$j\to j+1$ for~$0\le j<6$, and two unoriented~$a$-edges~$\{0,1\}$ and~$\{4,6\}$. A reduced path reads a reduced word in~$G$ since from each vertex there is at most one step of each of the three labels~$a,b,b^{-1}$. The two fundamental loops relative to the path tree based at~$0$ read~$x,y$. This proves freeness.

Its universal cover identifies with a subtree~$T$ of the Cayley tree of~$G$ by reading labels from the identity. Left translation by~$H$ acts with quotient the labeled graph. If~$g\in G\setminus H$, common vertices of~$T$ and~$gT$ project to \emph{distinct} vertices in the two quotient graphs. Indeed vertices of~$T$ over~$j$ are~$Hb^j$. Thus a common geodesic projects to a reduced path in the off-diagonal graph of pairs of vertices taking steps of equal label. The~$b$-edges there form finite chains indexed by the nonzero difference of the two coordinates. The positive differences of the four endpoints~$\{0,1,4,6\}$ are precisely~$1,\ldots,6$, each once. Thus each chain has at most one vertex admitting an~$a$-step, and this step changes the chain because no second ordered pair of endpoints has the same nonzero difference. The off-diagonal graph is a forest. A nontrivial element of~$H\cap gHg^{-1}$ would have infinite order and an axis in both subtrees, giving a bi-infinite reduced path in this finite forest.

Finally if~$g\in\Gamma\setminus G$, write~$g=g_1 w g_2$ with~$g_i\in G$ by stripping the maximal initial and terminal strings of free product syllables belonging to~$G$. The first and last syllables of~$w$ lie in $(C_2\times\Z)\setminus C_2$. For~$h\in G\setminus C_2$, the word~$whw^{-1}$ retains a syllable outside~$C_2$ in the first free factor, since~$h$ contains a nontrivial~$b$-syllable. Hence~$G\cap gGg^{-1}$ is contained in~$g_1 C_2 g_1^{-1}$. The subgroup~$H$ is torsion free, which finishes the proof.
\end{proof}

\begin{lemma}\label{volume}
There are~$\delta,\kappa>0$ such that for independent Haar matrices~$U,V$ of size~$n$ and all sufficiently large~$n$,
\begin{equation*}
  \Prob\left\{\inf_{A=A^*=A^{-1}}
        \|V-(U^*A)^4 A(U^*A)^{-6}\|_2<\delta\right\}\le e^{-\kappa n^2}\,.
\end{equation*}
\end{lemma}
\begin{proof}
For~$0<t<1$, the symmetries admit a~$t$-net in normalized~$2$-norm of cardinality at most $(n+1)(C/t)^{n^2/2}$. Indeed rank-$j$ projections have the form~$e^K p_j e^{-K}$ for a fixed rank-$j$ projection~$p_j$ and a skew-adjoint~$K$ off-diagonal relative to~$p_j$ with~$\|K\|\le\pi/2$. To see this, rotate the principal two-planes from one subspace to the other by their principal angles, leaving the common subspace fixed. The real dimension of the space of such off-diagonal generators is~$2j(n-j)$. The exponential on skew-adjoint matrices is~$1$-Lipschitz in~$2$-norm by Duhamel's formula. The net bound follows by Euclidean volume comparison and~$A=2p-1$.

By the Weyl integration formula~\cite[Theorem~3.1]{Meckes}, the probability of a ball of radius~$s$ centered at any fixed unitary is at most $(2s)^{n(n-1)}$ for~$n\ge2$. Indeed translate to the identity. For eigenvalues~$z_i$ in the event, $\sum_i|z_i-1|^2\le ns^2$, so~$\sum_{i<j}|z_i-z_j|^2\le n^2s^2$. Apply arithmetic--geometric mean to the squared Vandermonde in the eigenangle density with respect to product uniform measure, whose normalizing factor is~$1/n!$. Conditional on~$U$ the displayed word is~$11$-Lipschitz in~$A$ by telescoping. Taking~$t=\delta/11$ bounds the probability by
\begin{equation*}
          (n+1)(11C/\delta)^{n^2/2}(4\delta)^{n(n-1)}\,,
\end{equation*}
whose logarithm divided by~$n^2$ tends to~$\tfrac12\log(11C/\delta)+\log(4\delta)<0$ for sufficiently small~$\delta$.
\end{proof}

\Needspace{6\baselineskip}
\begin{proof}[Proof of Theorem~\ref{criterion}\textup{(3)}]
The algebra~$L(\Gamma)$ is~$L(\F_2)$, since its two free factors are diffuse separable abelian probability algebras. Embed it weakly coarsely into~$Q$ by taking the Haar realization of Corollary~\ref{random} at sizes~$n_j$. Indeed, the ordinary limits~\eqref{fixed} and the moment limits hold along~$\omega$ at these sizes, so the proof of the corollary applies unchanged. Restrict to~$L(H)\cong L(\F_2)$. By Lemma~\ref{mal}, the action of~$H\times H$ by left and inverse right translations on~$\Gamma\setminus H$ is free, so~$\ell^2(\Gamma\setminus H)$ is a direct sum of coarse bimodules. The other summand~$L^2(Q)\ominus L^2(L(\Gamma))$ remains weakly coarse on restriction, by injectivity of the minimal tensor product for inclusions and normality of the actions. Thus the restricted embedding is weakly coarse.

In~$L(\Gamma)$, identifying group elements with their unitaries, one has
\begin{equation*}
             b=x^*a,\qquad y=(x^*a)^4 a(x^*a)^{-6}\,.
\end{equation*}
If the restricted inclusion were existential, this relation could be approximated arbitrarily well by a symmetry in~$L(H)$ with~$x,y$ fixed. Indeed a symmetry in~$L(H)^\omega$ lifts to symmetries by spectral rounding. In fact, take self-adjoint contractive lifts and apply the Borel function that rounds~$t$ to the nearer sign, using~$1-|t|\le 1-t^2$.

By Lemma~\ref{volume} and Borel--Cantelli, choose a realization of the independent Haar pairs with joint moment convergence and with the infimum at least~$\delta$ eventually. Sending $(x,y)$ to this pair in an auxiliary matrix ultraproduct gives a trace embedding of~$L(H)$ by~\cite[Theorem~2.3]{HJK}. Every symmetry in that ultraproduct lifts to symmetries. Thus every symmetry~$s\in L(H)$ satisfies
\begin{equation*}
              \|y-(x^*s)^4s(x^*s)^{-6}\|_2\ge\delta\,.
\end{equation*}
This excludes existentiality and hence~$R_1$ by Lemma~\ref{encode}.
\end{proof}

\section{Orthogonal copies over the random factor}\label{sec:acl}

Return to the random inclusion. In Section~\ref{sec:loc} the low Gaussian degrees of a spectral cutoff detected its action on short words. We now use the same calculation in the opposite direction. For an equivariant vector asymptotically orthogonal to all words, the low Gaussian degrees of its rank-one operator vanish. This forces decorrelation even when the two inputs are very close.

\begin{lemma}\label{decor}
Fix a free ultrafilter~$\omega$. Let~$Z_n(X)$ and~$Z'_n(X)$ be measurable conjugation-equivariant matrices of~$2$-norm at most~$C$. For each word~$w$, assume that
\begin{equation*}
  \tr_n(w(X)^*Z_n(X)),\quad\tr_n(w(X)^*Z'_n(X))
       \longrightarrow 0\qquad\text{in probability along }\omega\,.
\end{equation*}
For~$0<\rho<1$, set~$X'=\rho X+\sqrt{1-\rho^2}\,G$ with~$G$ an independent copy of~$X$. Then
\begin{equation*}
  \lim_{n\to\omega}\E\big|\tr_n(Z_n(X)^*Z_n'(X'))\big|^2=0\,.
\end{equation*}
\end{lemma}
\begin{proof}
Let~$A_n(X)$ be the operator of rank at most one given by~$\xi\mapsto Z_n(X)\tr_n(Z_n(X)^*\xi)$ on~$\HH_n$, of Hilbert--Schmidt norm at most~$C^2$. Its degree-$l$ Gaussian polynomial truncation~$J_{n,l}$ is equivariant and satisfies Lemma~\ref{fft}. Also~$\|\Pi_{n,l}Z_n\|_2\to_\omega0$ in probability by the word Gram bound. Thus~$\langle J_{n,l}Z_n,Z_n\rangle\to_\omega0$ in probability by splitting off~$\Pi_{n,l}$. The resulting scalar is uniformly integrable by the~$L^2$ bound on~$\|J_{n,l}\|_{\HS}$. Orthogonal projection gives
\begin{equation*}
   \E\|J_{n,l}\|_{\HS}^2
       =\E\,\langle J_{n,l}Z_n,Z_n\rangle\longrightarrow_\omega0\,.
\end{equation*}
With~$A_n'$ defined analogously, the expectation in the assertion equals~$\E\ip{A_n(X)}{A_n'(X')}_{\HS}$. Mehler's identity weights degree~$d$ by~$\rho^d$. Cauchy--Schwarz bounds the contribution through degree~$l$ by~$o_\omega(1)$ and the tail by~$\rho^{l+1} C^4$. Let~$l\to\infty$.
\end{proof}

For a bounded tuple~$y$ in~$Q=\Q_\omega$, its \emph{type over~$M$} consists of the values in~$Q$ of all continuous first-order formulas in~$y$ with parameters in~$M$. We use operator norm balls as sorts, equipped with the~$2$-metric. On each choice of sorts a countable dense family of formulas and parameters suffices. We use the ultraproduct theorem and countable saturation in the tracial language~\cite[Propositions~4.3 and~4.11]{FHS}.

The generators~$s$ suffice as parameters. Indeed, for~$a\in M$ in the ball of radius~$R$, choose polynomials with~$\|p_k(s)-a\|_2\le k^{-2}$. For every formula~$\psi$ on this ball,
\begin{equation*}
   \psi(a,y)=\lim_{k\to\infty}\inf_{\|w\|\le R}
          \big(\psi(w,y)+k\|w-p_k(s)\|_2\big)\,.
\end{equation*}
Test at~$w=a$ for the upper bound. Since~$\psi$ is bounded, near minimizers are within~$O(1/k)$ of~$a$ in~$2$-norm, so uniform continuity gives the reverse bound. Only the distance term uses a larger ball for the polynomial. The same argument works for tuples and other generating sets.

\begin{theorem}\label{copies}
Almost surely in either model, for every free~$\omega$ and every intermediate algebra~$M\subset P\subset Q$ with separable predual, there are embeddings~$\pi_i:P\to Q$, $i\in\N$, fixing~$M$ pointwise, such that each finite tuple in~$P$ and its image have the same type over~$M$ in~$Q$, and
\begin{equation}\label{ortho}
   \big(L^2(\pi_i(P))\ominus L^2(M)\big)
       \perp\big(L^2(\pi_j(P))\ominus L^2(M)\big)
              \qquad(i\ne j)\,.
\end{equation}
\end{theorem}
\begin{proof}
\emph{A common event.} We work with GUE inputs clipped to the fixed norm box of Section~\ref{sec:rank}, denoting this operation by~$X\mapsto\widehat X$. For tuples put~$d_2(x,y)^2=\sum_j\|x_j-y_j\|_2^2$. Spectral clipping is metric projection onto the self-adjoint norm box. For a countable dense family of continuous formulas~$\psi$, almost surely
\begin{equation}\label{typical}
    \psi^{M_n}(\widehat X)-\E\psi^{M_n}(\widehat X)\to0\,.
\end{equation}
Each formula has a modulus of continuity for~$d_2$ independent of~$n$. Gaussian isoperimetry applied to the two median sets gives tails~$O(\exp(-c n^2))$ at each fixed precision. Indeed~$d_2$ is Euclidean distance divided by~$\sqrt n$ and the coordinate variance is~$1/n$. Uniform boundedness allows replacement of medians by means. One can use rational Lipschitz connectives throughout. By uniform approximation the conclusion holds for all formulas, including real constants and infima over finitely many norm balls. Take this common event before fixing the ultrafilter or the type.

\emph{Equivariant representatives.} Fix a realization in this event with moment convergence and the eventual norm bound. Fix~$\omega$ and~$P$, and take $(x_j)$ dense in the unit ball of~$P$ for the~$2$-norm. Put~$z_j=(x_j-E_Mx_j)/2$. These centered contractions generate~$P$ together with~$M$, and their linear span is dense in~$L^2(P)\ominus L^2(M)$. Choose a dense list of formulas~$\psi_j$ including real and imaginary parts of all word tests against each~$z_i$, and set~$a_j=\psi_j^Q(s,z)$. Each formula uses finitely many coordinates. Put
\begin{equation*}
    e_{n,l}(X)=\inf_v\max_{j\le l}|\psi_j^{M_n}(\widehat X,v)-a_j|\,,
\end{equation*}
where the infimum runs over the required finitely many contractions. By the ultraproduct theorem this expression on the fixed realization tends to zero along~$\omega$. Thus~\eqref{typical} gives~$\lim_{n\to\omega}\E e_{n,l}=0$ for each~$l$. Choose~$l(n)\to_\omega\infty$ slowly enough that~$\E e_{n,l(n)}\to_\omega0$. For example take the largest~$l\le n$ with~$\E e_{n,l}\le1/l$, using one if none exists.

Choose measurable equivariant contractions~$Z_{i,n}(X)$ attaining the infimum to within~$1/n$, filling unused coordinates with zero. Diagonalize the first uncut input with increasing simple eigenvalues and choose phases making the off-diagonal entries of the first column of the second input positive real. Since the two inputs are independent and~$r\ge2$, this almost surely fixes the basis up to one scalar. In this basis choose the first suitable tuple of contractions from a countable dense set, then conjugate back. Use zero on the invariant null exceptional set. Such a basis can be chosen measurably, for example by projecting coordinate vectors onto the simple eigenspaces. The common scalar cancels on conjugating back. Every fixed formula is matched in probability along~$\omega$ by Markov's inequality. In particular Lemma~\ref{decor} applies to every pair of coordinates, since clipping is inactive with probability tending to one.

\emph{Several copies at the same input.} Fix~$q\ge2$ and take~$X_i=\lambda X+\sqrt{1-\lambda^2}\,G_i$ for~$1\le i\le q$, with independent fresh copies~$G_i$ and~$0<\lambda<1$. The pairwise correlations are~$\lambda^2$. Each $(\widehat X_i,Z_{\cdot,n}(X_i))$ matches the target formula values in probability along~$\omega$. For~$i\ne j$, Lemma~\ref{decor} gives
\begin{equation*}
     \tr_n(Z_{a,n}(X_i)^* Z_{b,n}(X_j))\longrightarrow0
            \quad\text{in probability along }\omega
\end{equation*}
for every~$a,b$. Replacing the parameters~$\widehat X_i$ by~$\widehat X$ costs arbitrarily little in expectation as~$\lambda\uparrow1$, uniformly in~$n$ for each fixed formula, since~$\E d_2(X_i,X)^2=2r(1-\lambda)$ and clipping is contractive.

For a finite list of the type and orthogonality conditions, take the infimum over the required witness tuples of the maximum absolute error at~$\widehat X$. This is a formula in~$\widehat X$ alone. The preceding construction bounds its expectation by a quantity tending to zero, first along~$\omega$ at fixed~$\lambda$ and then as~$\lambda\uparrow1$. By~\eqref{typical} these finite conditions are approximately satisfiable in~$Q$ on the original realization. Countable saturation, or a diagonal choice of representatives for the successive finite lists, gives countably many simultaneous copies. Equality of moments gives embeddings of~$P$ fixing~$M$. The preceding infimum formula applied to polynomials in~$(s,z)$ gives preservation of the full type of each tuple in~$P$. Since the centered generators span a dense subspace of the complement, the cross inner products give~\eqref{ortho}.

For Haar inputs,~\eqref{coupling} identifies the two generated subalgebras in every~$\Q_\omega$ simultaneously. One can start with the Haar matrices and adjoin independent ordered GUE spectra in their ordered eigenbases. Fubini's theorem applied to the common Gaussian event and~\eqref{coupling} gives the assertion for almost every Haar sequence.
\end{proof}

Write~$\operatorname{acl}_Q(M)$ for the elements whose type over~$M$ has relatively compact realization set in the countably saturated~$Q$.

\begin{corollary}\label{acl}
Almost surely in either model, for all free~$\omega$ one has~$\operatorname{acl}_{\Q_\omega}(M)=M$. Every relatively~$2$-norm compact solution set of conditions over~$M$ on a finite tuple of bounded variables in~$\Q_\omega$ is contained in the corresponding power of~$M$.
\end{corollary}
\begin{proof}
For any finite tuple~$y$ in~$Q$, take~$P=\vN(M,y)$. The copies of~$y$ in Theorem~\ref{copies} have the same type over~$M$, and their pairwise distances are
\begin{equation*}
      d_2(\pi_i(y),\pi_j(y))=\sqrt2\,d_2(y,E_M y)
                      \qquad (i\ne j)\,,
\end{equation*}
by orthogonality, with the expectation taken coordinatewise. This rules out relative compactness if even one coordinate lies outside~$M$. Elements of~$M$ are fixed by their types over~$M$.
\end{proof}

\Needspace{10\baselineskip}
\section{Near minimizers of trace polynomials}\label{sec:packing}

Consider a trace polynomial whose infimum drops when we pass from the free group factor to a matrix ultraproduct. We describe the size of the set of near minimizers at two scales. At a fixed positive distance, distinct witnesses come from the orthogonality in Theorem~\ref{copies}. At smaller distances, conjugating a single witness already gives exponentially many points.

Use the GUE inputs~$X$ of Section~\ref{sec:rank}. Let~$Y=(Y_1,\ldots,Y_m)$ and~$y=(y_1,\ldots,y_m)$ range over self-adjoint contractions in the matrices and in~$M$, respectively. Write~$f_n$ and~$f_M$ for the evaluations of a fixed real polynomial in the real and imaginary parts of normalized word traces. With~$d_2$ as in Section~\ref{sec:acl}, put
\begin{equation*}
   b=\inf_y f_M(s,y),\qquad b_n(X)=\min_Y f_n(X,Y),\qquad
   S_n(X,t)=\{Y:f_n(X,Y)\le b_n(X)+t\}\,.
\end{equation*}

\subsection{Two scales of separation}

\begin{proposition}\label{pack}
Suppose that along a subsequence, for some~$\gamma>0$,
\begin{equation*}
    \Prob\{b_n(X)\le b-3\gamma\}\longrightarrow1\,.
\end{equation*}
There exist~$d,c,C,t_0>0$ such that, almost surely, for every integer~$q\ge1$ and~$0<t<t_0$, the following holds eventually along the subsequence. The set~$S_n(X,t)$ contains~$q$ subsets at pairwise distance at least~$d$. Each has diameter at most~$C\sqrt t$ and contains at least~$\exp(cn^2)$ points separated by~$c\sqrt t$.
\end{proposition}

\begin{proof}
On the fixed norm box, telescoping products gives a Lipschitz bound~$L\ge1$ for~$f_n$ uniform in~$n$, valid also in tracial von Neumann algebras. Clipping~$X$ and taking the minimum over~$Y$ preserves the Lipschitz bound in~$X$. The hypothesis forces the clipped medians to be at most~$b-3\gamma$ eventually, since clipping is inactive with probability tending to one. By Gaussian concentration and~\eqref{box}, almost surely~$b_n(X)\le b-2\gamma$ eventually along the subsequence. Fix such a realization in the common event of Theorem~\ref{copies}.

\emph{Separation at a fixed distance.}
Set~$v=\gamma/L$. For each fixed~$q,t$ and all sufficiently large indices on the subsequence, there are~$q$ centers~$Y^{(i)}\in S_n(X,t/4)$ at mutual distance at least~$2v$, each satisfying
\begin{equation}\label{variance}
    V(Y^{(i)})\ge v^2,\qquad
    V(Y)=\sum_{a=1}^m\|Y_a-\tr_n(Y_a)1\|_2^2\,.
\end{equation}
Otherwise take a free ultrafilter supported on a further subsequence where this fails. A tuple~$y$ of exact matrix minimizers in the ultraproduct satisfies~$f_Q(s,y)\le b-2\gamma$, whereas~$f_Q(s,E_M y)\ge b$. Thus~$d_2(y,E_M y)\ge2v$. Theorem~\ref{copies} applied to~$\vN(M,y)$ gives~$q$ copies of this minimizer at mutual distance at least~$2\sqrt2\,v$. Each has distance at least~$2v$ from the scalar tuples, since the scalars belong to~$M$. Lifting to self-adjoint contractions transfers the strict margins in the distance, variance and near-minimality conditions to an~$\omega$-large set, a contradiction.

\emph{Packing near a center.}
Fix one center~$Y$. For a Hermitian matrix~$H$ of norm at most~$K_0$ set~$Y_H(u)=(e^{iuH}Y_a e^{-iuH})_{a=1}^m$. The first two derivatives of each coordinate are given by single and double commutators, bounded in operator norm by~$2K_0$ and~$4K_0^2$, respectively. The second derivative of~$f_n(X,Y_H(u))$ is consequently bounded by a constant~$B$ independent of~$n,H,Y$. Adding the Taylor bounds at~$u$ and~$-u$ cancels the linear term. Since~$f_n(X,Y_H(-u))\ge b_n(X)$, we obtain
\begin{equation*}
   f_n(X,Y_H(u))\le 2 f_n(X,Y)-b_n(X)+Bu^2
                         \le b_n(X)+t/2+Bu^2\,.
\end{equation*}
Choose~$u=\alpha\sqrt t$ with~$\alpha>0$ fixed and~$B\alpha^2\le1/2$. Every such conjugate belongs to~$S_n(X,t)$ and has distance at most~$2\sqrt m K_0u$ from~$Y$.

To choose many directions, take independent GUE matrices~$H,H'$ before imposing the norm bound. With~$[H,Y]=([H,Y_a])_a$, put~$D=d_2([H,Y],[H',Y])$. The covariance identities~$\E H^2=1$ and~$\E HAH=\tr_n(A)1$ give
\begin{equation*}
        \E D^2=4 V(Y)\ge4v^2\,.
\end{equation*}
The Lipschitz constant of~$D$ in unnormalized Euclidean coordinates is at most~$2\sqrt{2m/n}$, since~$\|[H,Y_a]\|_2\le2\|H\|_2$. Gaussian concentration gives~$\operatorname{Var}D=O(n^{-2})$ by integrating the tails, hence~$\E D\ge3v/2$ for large~$n$. The same concentration bound yields~$\Prob(D<v)\le 2e^{-c_0 n^2}$ for some~$c_0>0$. Conditioning both matrices on the norm bound increases this probability by at most a factor of four for large~$n$. A union bound over pairs of~$\lceil e^{c_0 n^2/4}\rceil$ independent conditioned matrices therefore gives a family with all commutator distances at least~$v$.

For these directions the Taylor remainder in the tuple~$2$-norm is at most~$2\sqrt m K_0^2u^2$ per tuple. Their conjugates have pairwise distances at least~$uv-4\sqrt m K_0^2u^2\ge uv/2$ for sufficiently small~$t_0$. Decrease~$t_0$ further so that the radii about the centers are at most~$v/2$. The distance between different families is then at least~$v$. This proves the assertion with~$d=v$ and suitable~$c,C$. The argument after fixing the realization is deterministic for every~$q,t$.
\end{proof}

In particular, for the largest cardinality~$K_n(X,t)$ of a~$c\sqrt t$-separated subset of~$S_n(X,t)$, Fatou's lemma gives~$\liminf_n n^{-2}\E\log K_n(X,t)\ge c$ along the subsequence for each~$0<t<t_0$. These cardinalities are measurable since the existence of a fixed finite separated family is a closed condition by compactness of the witness space.

\subsection{A uniform gap for matrix models}

The preceding proposition concerns one fixed test. The next observation characterizes when a single test works for every sufficiently accurate bounded matrix model. For $j\ge1$ let $\Gamma_j(n)$ be the set of self-adjoint $r$-tuples $X$ of size $n$ with $\max_i\|X_i\|\le K_0$ and
\begin{equation*}
   |\tr_n(w(X))-\tau(w(s))|<1/j\qquad (|w|\le j).
\end{equation*}
These sets are nonempty for all sufficiently large $n$ at each fixed $j$, by GUE moment convergence and~\eqref{box}.

\begin{proposition}\label{uniform}
The following assertions are equivalent.
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
\item There is no existential embedding of $M$ into any tracial matrix ultraproduct with dimensions tending to infinity along a free ultrafilter on $\N$.
\item There exist a real polynomial $f$ in traces as above, $j\ge1$ and $\gamma>0$ such that, for all sufficiently large $n$ and every $X\in\Gamma_j(n)$,
\begin{equation*}
          \min_Y f_n(X,Y)\le \inf_y f_M(s,y)-3\gamma .
\end{equation*}
\end{enumerate}
\end{proposition}

\begin{proof}
Lift the images of $s$ to self-adjoint matrices of norm at most $K_0$ by spectral truncation. The lifts belong to $\Gamma_j$ on an ultrafilter-large set for each fixed $j$. Under (2) coordinatewise minimizers would yield a tuple whose moments with $s$ cannot be matched in $M$. Indeed, any contractive approximants can be made self-adjoint by taking real parts, since we may test all $*$-words. Thus (2) implies (1).

Conversely, enumerate as $f_1,f_2,\ldots$ all finite sums of terms $|\tau(w)-z|^2$ for joint words $w$ and $z\in\mathbb Q+i\mathbb Q$, allowing any finite number of self-adjoint contraction variables. Write $b_i=\inf_y f_{i,M}(s,y)$. Suppose that for each $j$ there are arbitrarily large $n$ and some $X\in\Gamma_j(n)$ satisfying
\begin{equation}\label{diagonal}
    \min_Y f_{i,n}(X,Y)\ge b_i-1/j\qquad(1\le i\le j).
\end{equation}
Choose one such tuple for each $j$, with strictly increasing sizes. The limiting moments give an embedding of $M$ in their tracial ultraproduct. Every test $f_i$ has infimum at least $b_i$ there, by lifting self-adjoint contractions, and at most $b_i$ by inclusion.

For any tuple of self-adjoint contractions in this ultraproduct, approximate the targets of a finite list of its joint moments with $s$ by rational complex numbers. The corresponding test has arbitrarily small infimum in $M$, giving the required finite matching by the triangle inequality. For a separable intermediate algebra, use a countable generating family of self-adjoint contractions and diagonalize the matches. The resulting embedding into $M^\omega$ fixes $s$, hence all of $M$. This proves existentiality.

Under (1), therefore, for some $j$ every sufficiently large model in $\Gamma_j(n)$ fails at least one of the first $j$ tests in~\eqref{diagonal}. To combine them, give $g_i=f_i-b_i$ disjoint witness variables. Put $F_1=g_1$ and introduce fresh self-adjoint contractions $Z_i$ by
\begin{equation*}
    F_{i+1}=\frac{1+\tau(Z_i)}2 F_i+
                 \frac{1-\tau(Z_i)}2 g_{i+1}\, .
\end{equation*}
The trace here is that of the ambient algebra. Each expression is a convex combination, and $Z_i=\pm1$ selects either endpoint. Thus the infimum of $F_j$ equals the minimum of the $j$ infima. It is zero in $M$ and at most $-1/j$ on all the indicated matrix models. Take $f=F_j$ and $\gamma=1/(3j)$.
\end{proof}

\paragraph{Consequences for the random embedding.}
The nonexistence theorem in~\cite[Theorem~1.1]{Sun} gives part~\textup{(1)} of Proposition~\ref{uniform}. Since GUE tuples belong to each fixed $\Gamma_j(n)$ with probability tending to one, Proposition~\ref{pack} then applies to a fixed test along the full sequence of dimensions. The same obstruction has a linear-algebraic consequence. The random embeddings satisfy $R_2^0$ by Corollary~\ref{random} and Theorem~\ref{criterion}, while~\cite[Corollary~8.2]{Sun} gives a universal $\eps_*>0$ for which $R_{1+\eps_*}$ already fails at matrix level one. Thus the norm allowed for the matching matrix separates the random Akemann--Ostrand estimate from existentiality even for a single centered unitary.

\end{document}